\documentclass[11pt]{article}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\AGL}{\operatorname{AGL}}

\title{Thakur's question (B) in degrees $5$ and $7$:\\ the characters of order $d$, and a reduction for every prime degree}
\author{David Niedbala Giraudin\\ Independent researcher, France\\ ORCID 0009-0009-1526-1178}
\date{December 2026}

\begin{document}\sloppy
\maketitle

\begin{abstract}\sloppy
Let $q$ be odd, $d$ an odd prime dividing $q-1$, and $\chi$ a character of $\F_q^\times$ of order $d$.
For a monic irreducible $P\in\F_q[t]$ of degree $d$ let $S(P)=D_0D_1\cdots D_{d-1}\bmod P\in\F_q^\times$, the quantity of Thakur's question (B).
We prove, for $d=5$ and $d=7$,
\[
\sum_{\deg P=d}\chi\bigl(S(P)\bigr)=\frac{q-1}{d}\,g\bigl(\chi^{(d-1)/2}\bigr)^d ,
\]
where $g$ is the Gauss sum of $\F_q$.
Two ingredients are general: an exact evaluation of $\sum_f(\chi\eta)(\disc f)$ over \emph{all} monic $f$ of any degree ($\eta$ quadratic, $\chi$ of any odd order), and, for every odd prime $d$, the identification of the relevant $\ell$-adic cohomology as the $S_d$-module $\Ind_{\AGL_1(\F_d)}^{S_d}(\varepsilon)$, $\varepsilon$ the Legendre character.
This module carries in fact an action of $S_{d+1}$ commuting with Frobenius, and we prove that it is $\Ind_{\mathrm{PGL}_2(\F_d)}^{S_{d+1}}(\varepsilon')$ for every odd prime $d$; for every prime $d$ the formula is reduced to a statement on the Frobenius eigenvalues of its components of near-hook shape $(a,2,1^b)$, which is empty for $d=5,7$; for $d=11$ this statement passes a test on the top Hodge pieces, verified by computation. For $d=5$ and characters of order $10$ (when $20\mid q-1$) we express the sum through one Selberg character sum of Evans.
Nothing in this note has been checked by a third party.
\end{abstract}

\section{Setting and statements}

Throughout, $q$ is odd, $\psi$ is the additive character $x\mapsto e^{2\pi i\Tr_{\F_q/\F_p}(x)/p}$ of $\F_q$, $\eta$ is the quadratic character, and for a character $\lambda$ of $\F_q^\times$ (extended by $\lambda(0)=0$) we put $g(\lambda)=\sum_{x\in\F_q}\lambda(x)\psi(x)$, with $g(1)=-1$.
For a monic $f$ of degree $n$, $\disc f=(-1)^{n(n-1)/2}\Res(f,f')$.

Let $P$ be monic irreducible of degree $d$ with roots $\theta_i=\theta^{q^i}$. Since $D_i\equiv\prod_{j<i}(\theta_i-\theta_j)\pmod P$, $S(P)=\pm\prod_{j<i}(\theta_i-\theta_j)$, so $S(P)^2=\disc P$ exactly (as $\disc P=\prod_{j<i}(\theta_i-\theta_j)^2$) and $S(P)\in\F_q$ for $d$ odd. If $\chi$ has odd order $d$ then $\chi(-1)=1$ and
\begin{equation}\label{eq:SD}
\chi(S(P))=\chi(\disc P)^{(d+1)/2}.
\end{equation}
Write $m=(d-1)/2$ and $T_d(\chi)=\sum_{\deg P=d}\chi(S(P))$.

\begin{conjecture}\label{conj}
For $d$ an odd prime, $d\mid q-1$, and $\chi$ of order $d$:\quad
$T_d(\chi)=\dfrac{q-1}{d}\,g(\chi^m)^d$. Equivalently, by \eqref{eq:SD},
\begin{equation}\label{eq:conjdisc}
\sum_{\deg P=d}\chi(\disc P)=\frac{q-1}{d}\,g(\bar\chi)^d .
\end{equation}
\end{conjecture}

The main results are:

\begin{theorem}\label{thm:all}
Let $\chi$ have odd order $d\ge3$, $d\mid q-1$, and $n\ge1$. Put $\Phi_0=1$, $\Phi_j=q^{2j}-q^{2j-1}$ $(j\ge1)$. Then
\[
\sum_{\substack{f\ \mathrm{monic}\\ \deg f=n}}(\chi\eta)(\disc f)
=g(\chi)^{-n}\Bigl[(q-1)\,[\,d\mid n\,]\sum_{0\le j<\frac{n-1}{d}}q^{n-j}\Phi_j
\;+\;[\,d\mid n-1\,]\;g(\chi)\,q^{\,n-j_0}\Phi_{j_0}\Bigr],
\]
with $j_0=(n-1)/d$. In particular, for $n=d$ the sum equals $(q-1)\,g(\bar\chi)^d$.
\end{theorem}

\begin{theorem}\label{thm:d5}
Conjecture~\ref{conj} holds for $d=5$ and $d=7$: for $q$ odd, $q\equiv1\pmod d$ and $\chi$ of order $d$,
\[
T_5(\chi)=\frac{q-1}{5}\,g(\chi^2)^5,\qquad T_7(\chi)=\frac{q-1}{7}\,g(\chi^3)^7,
\]
equivalently $\sum_{\deg P=d}\chi(\disc P)=\frac{q-1}{d}\,g(\bar\chi)^d$ for $d=5,7$.
\end{theorem}

\begin{theorem}\label{thm:red}
Let $d$ be an odd prime, $d\mid q-1$, $q$ odd. There is a pure $(d-2)!$-dimensional $\ell$-adic space $H$ with commuting actions of $S_d$ and of Frobenius $F$ such that
\begin{enumerate}
\item as an $S_d$-module, $H\cong\Ind_{\AGL_1(\F_d)}^{S_d}(\varepsilon)$, where $\AGL_1(\F_d)=\{x\mapsto ux+b\}$ acts on the labels $\F_d=\{1,\dots,d\}$ and $\varepsilon(x\mapsto ux+b)=\bigl(\tfrac{u}{d}\bigr)$;
\item writing $M_j=\operatorname{Hom}_{S_d}(\wedge^j\mathrm{std},H)$, Conjecture~\ref{conj} in the form \eqref{eq:conjdisc} for $(d,q,\chi)$ is equivalent to
\begin{equation}\label{eq:pair}
\sum_{j=0}^{d-2}(-1)^j\Tr(F\mid M_j)=0 ;
\end{equation}
\item the action of $S_d$ extends to an action of $S_{d+1}$ commuting with $F$, and \eqref{eq:pair} holds as soon as no irreducible constituent of $H$ under $S_{d+1}$ has shape $(a,2,1^b)$ $(a\ge2,\ b\ge0)$ (a constituent $(2,1^{d-1})$ never occurs, see the proof). This is the case for $d=3,5,7$.
\end{enumerate}
For $d=5$ the only hook in $H$ is the sign ($H\cong\mathrm{sgn}\oplus V_{(3,2)}$), so \eqref{eq:pair} is empty; for $d=7$ part (3) applies. This gives Theorem~\ref{thm:d5}. For $d=3$, $H=\mathrm{sgn}$ has dimension one and the conjecture follows in the same way.
\end{theorem}

\section{Proof of Theorem~\ref{thm:all}}

For monic $f$ of degree $n$ let $\chi_f(a)=\chi(\Res(f,a))=\chi\bigl(\prod_{f(\beta)=0}a(\beta)\bigr)$ and let $r(a/f)$ be the coefficient of $t^{-1}$ in the expansion of $a/f$ at $\infty$. Define
\[
G_\chi(f)=\sum_{a\bmod f}\chi_f(a)\,\psi\bigl(r(a/f)\bigr).
\]

\begin{lemma}\label{lem:sqfree}
If $f$ is squarefree, $G_\chi(f)=(\chi\eta)(\disc f)\,g(\chi)^n$.
\end{lemma}
\begin{proof}
Let $A=\F_q[t]/f$, an \'etale algebra, $N=N_{A/\F_q}$, $\Tr=\Tr_{A/\F_q}$. By partial fractions $r(a/f)=\sum_\beta a(\beta)/f'(\beta)=\Tr(a/f')$, and $\chi_f(a)=\chi(N a)$. Substituting $a=bf'$ gives $G_\chi(f)=\chi(Nf')\sum_{b\in A}\chi(Nb)\psi(\Tr b)$. Here $Nf'=\Res(f,f')$ and $\chi(\Res(f,f'))=\chi(\disc f)$ since $\chi(-1)=1$. If $A=\prod_i\F_{q^{k_i}}$, the last sum is $\prod_i g_{q^{k_i}}(\chi\circ N)=\prod_i(-1)^{k_i-1}g(\chi)^{k_i}$ by Hasse--Davenport, i.e.\ $(-1)^{n-r}g(\chi)^n$ with $r$ the number of factors, and $(-1)^{n-r}=\eta(\disc f)$ by Stickelberger's theorem.
\end{proof}

\begin{lemma}\label{lem:nonsq}
If $f$ is not squarefree, $G_\chi(f)=0$.
\end{lemma}
\begin{proof}
Let $\pi^e\Vert f$ with $\pi$ irreducible, $e\ge2$. The factor $\chi_f(a)$ depends only on $a$ modulo the radical of $f$. Fix the class of $a$ modulo $\pi$ and modulo $f/\pi^e$, and vary $a$ by $(f/\pi^e)\pi c$ with $\deg c<(e-1)\deg\pi$. This changes $r(a/f)$ by $r(c/\pi^{e-1})$, the coefficient of $t^{(e-1)\deg\pi-1}$ in $c$, a nonzero linear form in $c$ since $e-1\ge1$; hence the additive sum over $c$ vanishes.
\end{proof}

\begin{proposition}\label{prop:allf}
$\displaystyle\sum_{\deg f=n}G_\chi(f)=(q-1)[d\mid n]\sum_{0\le j<\frac{n-1}{d}}q^{n-j}\Phi_j+[d\mid n-1]\,g(\chi^n)\,q^{n-j_0}\Phi_{j_0}$.
\end{proposition}
\begin{proof}
Exchange the sums: $\sum_f G_\chi(f)=\sum_{\deg a<n}\sum_f\chi(\Res(f,a))\,\psi(r(a/f))$. Since $f$ is monic of degree $n$ and $\deg a<n$, $r(a/f)$ is the coefficient $a_{n-1}$ of $t^{n-1}$ in $a$, independent of $f$. Write $a=c\hat a$ with $c\in\F_q^\times$, $\hat a$ monic of degree $k<n$. Then $\chi(\Res(f,a))=\chi(c)^n\chi(\Res(f,\hat a))$, and as $f$ runs over monic polynomials of degree $n\ge k$, $f\bmod\hat a$ is uniformly distributed. The function $f\mapsto\chi(\Res(f,\hat a))$ is the character $\prod_{\pi^e\Vert\hat a}(\chi\circ N_\pi)^e$ on units mod $\hat a$; it is trivial if and only if $d\mid e$ for all $\pi$, i.e.\ $\hat a=b^d$. Otherwise the sum over $f$ vanishes. For $\hat a=b^d$, $\deg b=j$, $dj<n$, the sum over $f$ is $\chi(c)^nq^{n-j}\Phi(b)$, where $\Phi(b)=|(\F_q[t]/b)^\times|$, and $\sum_{\deg b=j}\Phi(b)=\Phi_j$. Finally $\sum_c\chi(c)^n=(q-1)[d\mid n]$ when $dj<n-1$, and $\sum_c\chi(c)^n\psi(c)=g(\chi^n)$ when $dj=n-1$.
\end{proof}

Theorem~\ref{thm:all} follows from Lemmas~\ref{lem:sqfree}, \ref{lem:nonsq} and Proposition~\ref{prop:allf}, using $\chi^n=\chi$ when $n\equiv1\pmod d$. For $n=d$ only $j=0$ occurs and the sum is $(q-1)q^dg(\chi)^{-d}=(q-1)g(\bar\chi)^d$, since $g(\chi)g(\bar\chi)=q$.

\section{The cohomological framework}

Let $M=M_{0,d+1}=\{(y_1,\dots,y_d)\ \text{distinct}\}/\{y\mapsto cy+b\}$ over $\F_q$, and let $\mathcal L$ be the Kummer sheaf $\mathcal L_\chi(\disc)$, $\disc=\prod_{i<j}(y_i-y_j)^2$. It descends to $M$ because $\disc(cy+b)=c^{d(d-1)}\disc(y)$ and $\chi^{d(d-1)}=1$, and it is $S_d$-equivariant through the identity $\disc\circ w=\disc$ on $\mathrm{Conf}_d$; this is the equivariant structure used throughout, in particular in \eqref{eq:lef}.

\begin{lemma}\label{lem:pure}
$H^i_c(M_{\bar\F_q},\mathcal L)=H^i(M_{\bar\F_q},\mathcal L)=0$ for $i\ne d-2$, and $H:=H^{d-2}_c$ is pure of weight $d-2$ and of dimension $(d-2)!$.
\end{lemma}
\begin{proof}
On $\overline M_{0,d+1}$ (smooth, with normal crossings boundary, over $\mathbb Z$) the local monodromy of $\mathcal L$ along the boundary divisor where a set $S$ of $s$ labelled points collide ($2\le s\le d-1$) is $\chi^{s(s-1)}$, nontrivial since $d$ is prime and $d\nmid s(s-1)$; the divisors where points meet $\infty$ coincide with these (a set $T\ni\infty$ corresponds to its complement). The sheaf is tame ($p\nmid d$). Hence $Rj_*\mathcal L=j_!\mathcal L$, so $H_c=H$. Artin vanishing on the affine $M$ of dimension $d-2$ and Deligne's weight theorem \cite{De} give the concentration and purity. The dimension is $|\chi_{\rm top}(M_{0,d+1})|=(d-2)!$.
\end{proof}

For $w\in S_d$, the $w$-twisted $\F_q$-points of $\mathrm{Conf}_d$ correspond to squarefree monic $f$ of degree $d$ whose Frobenius acts on the roots with cycle type that of $w$, each $f$ giving $|C_{S_d}(w)|$ points. The affine group is connected and acts freely. With $c_w=\sum_{f\ \text{of type}\ w}\chi(\disc f)$, the Grothendieck--Lefschetz formula for the twisted Frobenius $wF$ gives
\begin{equation}\label{eq:lef}
\Tr(wF\mid H)=-\frac{|C_{S_d}(w)|}{q(q-1)}\,c_w .
\end{equation}

\begin{proposition}\label{prop:char}
The character of $H$ as an $S_d$-module is: $(d-2)!$ at $1$; $1$ on $d$-cycles;
\[-\varphi(k)\,(-k)^{a-1}(a-1)!\quad\text{on elements of cycle type }(k^a,1),\ ka=d-1,\ k\ge2;\]
and $0$ elsewhere. It equals the character of $\Ind_{\AGL_1(\F_d)}^{S_d}(\varepsilon)$.
\end{proposition}
\begin{proof}
By tame comparison \cite{SGA} the $S_d$-module $H$ is the corresponding Betti cohomology, concentrated in degree $d-2$, so its character is $(-1)^{d-2}$ times the equivariant Euler characteristic, computed by the fixed-point formula $\chi_c(M,\mathcal L)(w)=\sum_Z\chi(Z)\cdot\varepsilon_Z$ over the components $Z$ of $M^w$, with $\varepsilon_Z$ the scalar by which $w$ acts on the fibres of $\mathcal L|_Z$.
A configuration is fixed by $w\ne1$ if and only if an affine map $g$ satisfies $g(y_i)=y_{w(i)}$. Then $g$ has finite order, hence is a rotation $z\mapsto\zeta z$ about a centre, so $w$ has type $(k^a)$ or $(k^a,1)$ with $k=\operatorname{ord}\zeta$. For $d$ prime this leaves $d$-cycles and types $(k^a,1)$, $ka=d-1$.
For type $(k^a,1)$ there are $\varphi(k)$ components, each isomorphic to $\{z\in(\mathbb C^\times)^a:\ z_j^k\ \text{distinct}\}/\mathbb C^\times$, of Euler characteristic $(-k)^{a-1}(a-1)!$. The scalar $\varepsilon_Z$ is the monodromy of $\mathcal L_\chi$ along $c^{d(d-1)}$ for $c$ running from $1$ to $\zeta$; this is $\chi$ raised to $d(d-1)s/k=das$, i.e.\ $1$.
For a $d$-cycle the fixed points are the $d-1$ labelled regular $d$-gons; the corresponding scalars are $e^{2\pi i\,r(d-1)s/d}$, $s=1,\dots,d-1$, with sum $-1$.
Multiplying by $(-1)^{d-2}=-1$ gives the stated values. For the induced character: $\AGL_1(\F_d)$ has order $d(d-1)$, so its index is $(d-2)!$. It contains all $d-1$ nontrivial translations, on which $\varepsilon=1$, giving the value $1$. Its elements of type $(k^a,1)$ are the $d\varphi(k)$ maps $x\mapsto ux+b$ with $\operatorname{ord}u=k$, and $\bigl(\tfrac ud\bigr)=(-1)^a$ because $u$ is a square if and only if $k\mid\frac{d-1}2$, i.e.\ $a$ is even. The induced-character formula then gives $(-1)^a\varphi(k)k^{a-1}(a-1)!$, which is the same value. Other types meet $\AGL_1(\F_d)$ trivially.
\end{proof}

\begin{lemma}\label{lem:sd1}
$S_{d+1}$ acts on $(M,\mathcal L)$ over $\F_q$, extending the action of $S_d$.
\end{lemma}
\begin{proof}
View $M$ as the space of $d+1$ distinct points $[a_i:b_i]$ $(0\le i\le d)$ of $\mathbb P^1$ modulo $\mathrm{PGL}_2$, with $[a_0:b_0]=\infty=[1:0]$ and $[a_i:b_i]=[y_i:1]$ for $i\ge1$. Put $\Delta=\prod_{0\le i<j\le d}(a_ib_j-a_jb_i)^2$. Rescaling one point multiplies $\Delta$ by $\lambda^{2d}$, and $g\in\mathrm{GL}_2$ multiplies it by $\det(g)^{d(d+1)}$; both are $d$-th powers, so $\mathcal L_\chi(\Delta)$ is a well-defined sheaf on $M$. It is $S_{d+1}$-equivariant because $\Delta$ is symmetric; indeed $S_{d+1}$ normalises $\mathrm{GL}_2\times\mathbb G_m^{d+1}$, which acts on $\Delta$ through the $S_{d+1}$-invariant character $(\det^{d+1}\prod\lambda_i^2)^d$, so there is no constant twist and the action commutes with Frobenius. In the chart above $\Delta=\prod_{1\le i<j\le d}(y_i-y_j)^2$, so $\mathcal L_\chi(\Delta)=\mathcal L$, with the same $S_d$-structure.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:red} and of Theorem~\ref{thm:d5}]
Since $F$ commutes with $S_d$, $\Tr(\tau F\mid H)=\sum_\rho\chi_\rho(\tau)\Tr(F\mid M_\rho)$ for a $d$-cycle $\tau$. Only hooks $\wedge^j\mathrm{std}$ have nonzero values on $\tau$, namely $(-1)^j$; the sign is $j=d-1$, with multiplicity one by Frobenius reciprocity, since $\mathrm{sgn}|_{\AGL_1(\F_d)}=\varepsilon$ by Zolotarev's lemma. By \eqref{eq:lef} for $w=\tau$ and for the sign projector, using Stickelberger's $\mathrm{sgn}(w_f)=\eta(\disc f)$,
\[
\begin{aligned}
\Tr(\tau F)&=-\frac{d}{q(q-1)}\sum_{\deg P=d}\chi(\disc P),\\
\Tr(F\mid M_{\mathrm{sgn}})&=-\frac{1}{q(q-1)}\sum_{\deg f=d}(\chi\eta)(\disc f).
\end{aligned}
\]
By Theorem~\ref{thm:all} the second sum is $(q-1)g(\bar\chi)^d$, so \eqref{eq:conjdisc} is equivalent to $\Tr(\tau F)=\Tr(F\mid M_{\rm sgn})$, i.e.\ to \eqref{eq:pair}.
For $d=5$, Proposition~\ref{prop:char} gives the character $(6,0,2,0,0,-2,1)$ on the classes
\[1,\ (12),\ (12)(34),\ (123),\ (123)(45),\ (1234),\ (12345),\]
which is $\mathrm{sgn}+\chi_{(3,2)}$. No hook other than the sign occurs, so \eqref{eq:pair} holds trivially.

For part (3), let $\tau\in S_d\subset S_{d+1}$ be a $d$-cycle (cycle type $(d,1)$ in $S_{d+1}$). By Lemma~\ref{lem:sd1}, $\Tr(\tau F\mid H)=\sum_\lambda\chi_\lambda(\tau)\Tr(F\mid M_\lambda)$, now over irreducibles $\lambda\vdash d+1$. By the Murnaghan--Nakayama rule, $\chi_\lambda(\tau)\ne0$ only if removing a rim hook of length $d$ from $\lambda$ leaves one box. This happens only for $\lambda=(d+1)$, $(1^{d+1})$ and $(a,2,1^b)$, and $\chi_{(1^{d+1})}(\tau)=1$. The constituent $(d+1)$ cannot occur, since its restriction $(d)$ does not occur in $H$. The sign of $S_d$ occurs only in $(1^{d+1})|_{S_d}$ and in $(2,1^{d-1})|_{S_d}$. The latter restriction contains $\mathrm{sgn}\otimes\mathrm{std}$, whose multiplicity in $H$ is $\langle\varepsilon\cdot\mathrm{sgn},\mathrm{std}\rangle_{\AGL_1(\F_d)}=\langle1,\mathrm{std}\rangle_{\AGL_1(\F_d)}=0$ by Zolotarev's lemma and double transitivity, so $(2,1^{d-1})$ never occurs. Hence, when no $(a,2,1^b)$ occurs, $\Tr(\tau F\mid H)=\Tr(F\mid M_{(1^{d+1})})=\Tr(F\mid M_{\mathrm{sgn}})$, which is \eqref{eq:pair}.
For $d=7$, Proposition~\ref{prop:char} gives the $S_7$-constituents of $H$:
\[(5,1,1),\ (4,3),\ (4,1,1,1),\ (3,3,1),\ (3,2,1,1),\ (2,2,2,1),\ (1^7),\]
each with multiplicity one. By the branching rule, the restriction of each $(a,2,1^b)\vdash8$ contains a constituent that is not on this list: $(6,2)\supset(6,1)$, $(5,2,1)\supset(5,2)$, $(4,2,1,1)\supset(4,2,1)$, $(3,2,1,1,1)\supset(3,1^4)$, $(2,2,1^4)\supset(2,1^5)$. So none occurs, and part (3) applies. Theorem~\ref{thm:d5} follows, the form for $S$ by \eqref{eq:SD}.
\end{proof}

\section{\texorpdfstring{Degree $7$: Frobenius data, and the general case}{Degree 7: Frobenius data, and the general case}}

For $d=7$, Proposition~\ref{prop:char} gives $H=(5,1,1)\oplus(4,1,1,1)\oplus(4,3)\oplus(3,3,1)\oplus(3,2,1,1)\oplus(2,2,2,1)\oplus\mathrm{sgn}$ (multiplicity free, dimension $120$). The hooks are $\wedge^2\mathrm{std}$, $\wedge^3\mathrm{std}$ and the sign, so \eqref{eq:pair} reads $\Tr(F\mid M_2)=\Tr(F\mid M_3)$.
For $q=29$ we computed all fifteen twisted sums $c_w$ (enumeration of all monic septics up to translation and scaling) and the Frobenius scalars on the seven components. Each scalar has absolute value $q^{5/2}$ and lies in $\mathbb Z[\zeta_7]$. Their valuations at the six primes above $29$, ordered so that the sign row reads $(0,\dots,5)$ (the rows are then the same for all six characters), are:

\begin{center}
\begin{tabular}{lcc}
\toprule
component(s) & dimension & valuations\\
\midrule
$(5,1,1)$ and $(4,1,1,1)$ (same scalar) & $15+20$ & $(2,3,0,5,2,3)$\\
$(3,3,1)$ and $(3,2,1,1)$ (same scalar) & $21+35$ & $(2,0,1,4,5,3)$\\
$(4,3)$ & $14$ & $(3,5,1,4,0,2)$\\
$(2,2,2,1)$ & $14$ & $(5,1,1,4,4,0)$\\
sign & $1$ & $(0,1,2,3,4,5)$\quad ($=-g(\bar\chi)^7/q$)\\
\bottomrule
\end{tabular}
\end{center}

These five eigenspaces are the restrictions of the five irreducible $S_8$-modules $(5,1,1,1)$, $(3,3,1,1)$, $(4,4)$, $(2,2,2,2)$, $(1^8)$, in accordance with Lemma~\ref{lem:sd1}. In particular $\Tr(F\mid M_2)=\Tr(F\mid M_3)$, as Theorem~\ref{thm:d5} requires.
The induced module $\Ind_{\mathrm{PGL}_2(\F_d)}^{S_{d+1}}(\varepsilon')$, with $\mathrm{PGL}_2(\F_d)$ acting on $\mathbb P^1(\F_d)$ and $\varepsilon'$ the character $\det$ modulo squares, has the same restriction to $S_d$ as $H$. For $d=5,7$ its decomposition is $(3,3)\oplus(1^6)$ and the five modules above, respectively. \begin{theorem}\label{thm:pgl}
For every odd prime $d$, $H\cong\Ind_{\mathrm{PGL}_2(\F_d)}^{S_{d+1}}(\varepsilon')$ as $S_{d+1}$-modules.
\end{theorem}
\begin{proof}
Both characters vanish on the classes with a fixed point outside those of $\mathrm{PGL}_2(\F_d)$ and agree there, since both restrict to $\Ind_{\mathrm{AGL}_1(\F_d)}^{S_d}(\varepsilon)$ (Theorem~\ref{thm:red}(1) and Mackey's formula, $\mathrm{PGL}_2(\F_d)$ being transitive on $\mathbb P^1(\F_d)$ with stabiliser $\mathrm{AGL}_1(\F_d)$). Let $g$ be fixed-point-free. A configuration fixed by $g$ is carried to itself by a unique Möbius transformation $h$, of finite order, with no fixed point in the configuration; so $g$ has type $(k^r)$ with $kr=d+1$, and $h$ is conjugate to $z\mapsto\omega z$, $\omega$ a primitive $k$-th root of unity, defined up to $\omega\leftrightarrow\omega^{-1}$ (exchange of the two fixed points). For $k>2$ the fixed locus has $\varphi(k)/2$ components, each isomorphic to $\{(1,z_2,\dots,z_r)\in(\mathbb C^\times)^r: z_i^k\text{ pairwise distinct}\}$, of Euler characteristic $(-k)^{r-1}(r-1)!$; for $k=2$ there is one component, the quotient of that space by the free involution $z_i\mapsto z_i^{-1}$. The local term of $g$ is a $d$-th root of unity (value of $\chi$) and has order dividing $k$, prime to $d$; so it is $1$. As $H$ is concentrated in degree $d-2$ (Lemma~\ref{lem:pure}), the Lefschetz formula gives $\chi_H(g)=(-1)^r\varphi(k)k^{r-1}(r-1)!/2$ for $g$ of type $(k^r)$, $k\ge2$, and $\chi_H(g)=0$ for the other fixed-point-free $g$. On the other side, the elements of $\mathrm{PGL}_2(\F_d)$ without fixed point on $\mathbb P^1(\F_d)$ lie in the $d(d-1)/2$ non-split tori (cyclic of order $d+1$); each torus has $\varphi(k)$ elements of order $k$, on which $\varepsilon'$ takes the value $(-1)^r$, and the centraliser of $g$ in $S_{d+1}$ has order $k^rr!$. Hence $\Ind(\varepsilon')(g)=k^rr!\cdot\frac{d(d-1)}2\varphi(k)(-1)^r/(d(d^2-1))=(-1)^r\varphi(k)k^{r-1}(r-1)!/2$.
\end{proof}
The two character formulas were also compared numerically for $d=5,7,11,13$ by enumerating $\mathrm{PGL}_2(\F_d)$.

For $d=11$ the hook multiplicities given by Proposition~\ref{prop:char} are $1,1,1,3,3,1$ for $j=2,\dots,7$, plus the sign, and the restriction argument no longer excludes the near-hooks $(8,2,1,1),\dots,(4,2,1^6)$. By Theorem~\ref{thm:pgl}, the near-hooks occurring are $(7,2,1^3)$, $(5,2,1^5)$ (multiplicity one) and $(6,2,1^4)$ (multiplicity two), and \eqref{eq:pair} becomes $\Tr(F\mid M_{(7,2,1^3)})+\Tr(F\mid M_{(5,2,1^5)})=\Tr(F\mid M_{(6,2,1^4)})$. The case $d\ge11$ is \textbf{open}.

\noindent\textbf{A Hodge test for $d=11$ (verified by computation).} An isomorphism $M_{(6,2,1^4)}\cong M_{(7,2,1^3)}\oplus M_{(5,2,1^5)}$ of compatible systems would preserve Hodge numbers. Write $m_k(\lambda)$ for the multiplicity of $\lambda$ in the top Hodge piece $\mathrm{gr}_F^{d-2}H(\chi^k)$, $1\le k\le d-1$; then \eqref{eq:pair} for $d=11$ implies $m_k(6,2,1^4)=m_k(7,2,1^3)+m_k(5,2,1^5)$ for every $k$. Since $H$ is pure, $\mathrm{gr}_F^{d-2}H(\chi^k)$ is the space of holomorphic top forms of the $\chi^k$-part of the cyclic cover: with $B\equiv2k\pmod d$, $-d<B<0$, $\beta=B/d$, these are the forms $f\,(\disc)^{\beta/2}\,\omega_0$ with $f$ an $\mathrm{SL}_2$-invariant of $d+1$ binary points of degree $-2-B$ in each point, vanishing to order at least $\lfloor-\beta\binom s2-(s-1)\rfloor+1$ when $s$ points collide ($3\le s\le d-1$), the $S_{d+1}$-action being twisted by $\mathrm{sgn}^{1+(2k-B)/d}$. Computing the $\lambda$-isotypic part through Young symmetrisers, with the vanishing conditions imposed at random collisions modulo the prime $2^{31}-1$, gives:
\begin{center}
\begin{tabular}{c|ccc}
$k$ & $(7,2,1^3)$ & $(5,2,1^5)$ & $(6,2,1^4)$\\\hline
$1$ & $0$ & $1$ & $1$\\
$2$ & $1$ & $0$ & $1$\\
$3,\dots,10$ & $0$ & $0$ & $0$
\end{tabular}
\end{center}
so that $m_k(6,2,1^4)=m_k(7,2,1^3)+m_k(5,2,1^5)$ for every $k$. The entries $0$ are exact: the condition rows reach the full rank of the isotypic part of the ambient space, and a rank argument on the integral lattice of solutions transfers the vanishing from $\F_{2^{31}-1}$ to $\mathbb C$. For the entries $1$, the upper bound is that of Theorem~\ref{thm:pgl}; for the lower bound, a symmetrised form is invariant under the row group of its tableau, so the vanishing conditions were imposed at every subset up to that group, at two independent random points each, starting from a basis of the full isotypic part of the ambient space (of dimensions $10$, $55$ for $k=1$ and $8$, $2$ for $k=2$); a one-dimensional space of solutions survives in each case. These four entries are therefore verified with a probability of error below $10^{-4}$, not proved.

\noindent\textbf{Verified, not proved ($d=5$).} For $q=11,31,41$ and the four characters $\chi^a$ of order $5$, Frobenius acts on $H=(1^6)\oplus(3,3)$ by $-g(\chi^{2a})^5/q$ on the sign component and by $-J(\chi^a,\chi^a)^3$ on $(3,3)$, where $J(\chi^a,\chi^a)=\sum_x\chi^a(x)\chi^a(1-x)$.

\begin{remark}
Theorem~\ref{thm:d5} concerns the characters of order $d$ of $S(P)$ ($d=5,7$). When $q\equiv1\pmod4$ the characters of order $2$ and $2d$ of $S(P)$ also contribute; they involve $\eta(S(P))$, which is not a function of $\disc P$. The characters of order $10$ in degree $5$ are treated in the next section.
\end{remark}

\section{Two-point sums; characters of order \texorpdfstring{$10$}{10} in degree \texorpdfstring{$5$}{5}}

For characters $A,B,\lambda$ of $\F_q^\times$ put
\[
\Sigma_n(A,B;\lambda)=\sum_{\substack{h\ \mathrm{monic}\\ \deg h=n}}A(h(0))\,B(h(1))\,\lambda(\disc h),
\]
a Selberg character sum in the sense of Evans. Let $\psi$ be a character of $\F_q^\times$ with $\psi^{d(d-1)}=1$ for which the conclusion of Lemma~\ref{lem:pure} holds for $\mathcal L_\psi(\disc)$, and let $H_\psi$ be the corresponding $S_d$-module with Frobenius. Put $A_k(\psi)=\sum_{f}\mathrm{tr}(\wedge^k\mathrm{std})(w_f)\,\psi(\disc f)$ (squarefree monic $f$ of degree $d$), so that $A_k(\psi)=-q(q-1)\Tr(F\mid M_k)$ by \eqref{eq:lef}.

\begin{proposition}\label{prop:twopoint}
If $H_\psi$ has no constituent $(d)$, $(d-1,1)$ or $(d-2,2)$, then
\[
A_2(\psi)=q(q-1)\,\Sigma_{d-2}(\psi^2,\psi^2;\psi).
\]
\end{proposition}
\begin{proof}
Let $K=S_2\times S_{d-2}$. By \eqref{eq:lef}, $\Tr(F\mid\operatorname{Hom}_K(\varepsilon\otimes1,H_\psi))=-\frac1{q(q-1)}\sum_{(g,h)}\eta(\disc g)^{e}\psi(\disc gh)$, over monic squarefree coprime $g,h$ of degrees $2$, $d-2$, with $e=1$ for $\varepsilon=\mathrm{sgn}$ and $e=0$ for $\varepsilon=1$. Since $\operatorname{Ind}_K^{S_d}(1\otimes1)=(d)+(d-1,1)+(d-2,2)$, the case $e=0$ gives $0$. The function $g\mapsto\sum_h\psi(\disc gh)$ is invariant under the affine group, which is transitive on split and on irreducible monic quadratics, both of cardinality $q(q-1)/2$. Hence its value $C_{\rm ns}$ on irreducible $g$ is $-C_s$, its value on $g=t(t-1)$. Since $\operatorname{Ind}_K^{S_d}(\mathrm{sgn}\otimes1)=\wedge^2\mathrm{std}\oplus\mathrm{std}$, the case $e=1$ gives $\Tr(F\mid M_2)=-C_s$. Finally $\disc(t(t-1)h)=\disc h\cdot h(0)^2h(1)^2$, so $C_s=\Sigma_{d-2}(\psi^2,\psi^2;\psi)$.
\end{proof}

\paragraph{Degree $7$.} For $d=7$ and $\psi$ of order $7$ the hypothesis holds (Proposition~\ref{prop:char}), so $A_2(\psi)=A_3(\psi)=q(q-1)\Sigma_5(\psi^2,\psi^2;\psi)$ (the second equality is Theorem~\ref{thm:d5}).

\paragraph{Characters of order $10$ in degree $5$.} Let $20\mid q-1$, $\chi$ of order $10$, and $\chi'$ of order $20$ with $\chi'^2=\chi$. Then $\chi(S(P))=\chi'(\disc P)$. The sheaf $\mathcal L_{\chi'}(\disc)$ descends to $M_{0,6}$ ($\chi'^{20}=1$). Its boundary monodromies are $\chi'^{2},\chi'^{6},\chi'^{12}$, all nontrivial, so Lemma~\ref{lem:pure} holds. Lemma~\ref{lem:sd1} does not apply, since $\chi'^{10}=\eta\ne1$. The fixed-point computation of Proposition~\ref{prop:char} applies with the local terms $(-1)$ on type $(2,2,1)$, $\pm i$ (sum $0$) on type $(4,1)$, and fifth roots of unity (sum $-1$) on $5$-cycles. It gives the character $(6,0,-2,0,0,0,1)$, that is $H_{\chi'}\cong\wedge^2\mathrm{std}$, irreducible.

\begin{theorem}\label{thm:ord10}
For $q$ odd with $20\mid q-1$, $\chi$ of order $10$ and $\chi'$ of order $20$ with $\chi'^2=\chi$,
\[
T_5(\chi)=\frac{A_2(\chi')}{5}=\frac{q(q-1)}{5}\,\Sigma_3\bigl(\chi'^2,\chi'^2;\chi'\bigr).
\]
\end{theorem}
\begin{proof}
Since $H_{\chi'}=\wedge^2\mathrm{std}$, $\Tr(\tau F)=\Tr(F\mid M_2)$, and \eqref{eq:lef} gives $T_5(\chi)=A_2(\chi')/5$. Proposition~\ref{prop:twopoint} applies.
\end{proof}

\paragraph{Closed forms (verified, not proved).} Write $\Sigma_n(A,B;\lambda)$ with $\lambda=\eta C$. The generic Selberg-type product
\[
\Pi_n(A,B,C)=\prod_{j=0}^{n-1}\frac{g(AC^j)\,g(BC^j)\,g(C^{j+1})}{g(ABC^{n-1+j})\,g(C)}
\]
is the shape of the evaluations of Selberg character sums by Anderson \cite{An}, Evans \cite{Ev} and van Wamelen (see \cite{Pa}). In the cases below $A=B$ lies in the group generated by $C$, the so-called metaplectic case, treated by van Wamelen rather than by \cite{An,Ev}. We have not compared the exact statement with these cases, so we record:
\begin{itemize}
\item $\Sigma_3(\chi'^2,\chi'^2;\chi')=\Pi_3(\chi'^2,\chi'^2,\eta\chi')$ for $q=41,61$ and the eight $\chi'$ of order $20$. Equivalently, $A_2(\chi')=\frac{q-1}{q}g(\chi')^2g(\chi'^2)g(\chi'^4)g(\chi'^6)g(\chi'^{13})^2$; this form was also checked for $q=101,181,241$.
\item $\Sigma_5(\psi^2,\psi^2;\psi)=\Pi_5(\psi^2,\psi^2,\eta\psi)$ for $q=29$ and the six $\psi$ of order $7$. Equivalently, $A_2(\psi)=A_3(\psi)=(q-1)q^{-4}g(\psi)^2g(\psi^2)^4g(\psi^4)^4g(\psi^6)^5$; this form was also checked for $q=43$.
\end{itemize}
If the evaluation of the metaplectic case applies in this form, Theorem~\ref{thm:ord10} gives a closed formula for $T_5(\chi)$ in terms of Gauss sums. The characters of order $2$ of $S(P)$ in degree $5$ remain untreated.

\section{Cyclic norms}
Let $d$ be an odd prime, $q\equiv1\pmod d$, $n=(d-1)/2$, and let $\chi$ have order $d$. For $\alpha\in\F_{q^d}\setminus\F_q$ and $1\le k\le n$ put
\[
C_k(\alpha)=N_{\F_{q^d}/\F_q}\bigl(\alpha^{q^k}-\alpha\bigr)\in\F_q^\times .
\]
Since $C_k(c\alpha+b)=c^dC_k(\alpha)$, the values $\chi(C_k(\alpha))$ depend only on the orbit of $\alpha$ under the affine group $\{x\mapsto cx+b\}$ of $\F_q$, which acts freely on $\F_{q^d}\setminus\F_q$. For $e\in(\Z/d)^n$ let
\[
G(e)=\sum_{\alpha}\ \prod_{k=1}^n\chi\bigl(C_k(\alpha)\bigr)^{e_k},\qquad J(m)=\frac{g(\chi^m)^d}{q},
\]
the sum running over a set of representatives of the affine orbits.

\begin{lemma}\label{lem:cyc}
If $P$ is the minimal polynomial of $\alpha$, then $S(P)=\pm\prod_{k=1}^nC_k(\alpha)$. Consequently $T_d(\chi^a)=\frac{q(q-1)}{d}\,G(a,\dots,a)$, and Conjecture~\ref{conj} for $\chi^a$ is equivalent to $G(a,\dots,a)=J(na)$.
\end{lemma}
\begin{proof}
With $\theta_i=\alpha^{q^i}$ ($i\in\Z/d$), each unordered pair $\{i,j\}$ has exactly one of $i-j$, $j-i$ in $\{1,\dots,n\}$ modulo $d$, and $C_k=\prod_{j\in\Z/d}(\theta_{j+k}-\theta_j)$. Hence $\prod_{j<i}(\theta_i-\theta_j)=\pm\prod_kC_k$; as $\chi(-1)=1$ the sign is harmless. Each $P$ has $d$ roots and each affine orbit has $q(q-1)$ elements.
\end{proof}

\begin{proposition}[one norm]\label{prop:onenorm}
For every $k\in\{1,\dots,n\}$ and $a\not\equiv0\pmod d$, $\displaystyle\sum_\alpha\chi\bigl(C_k(\alpha)\bigr)^a=J(a)$.
\end{proposition}
\begin{proof}
Let $\varphi$ be the Frobenius and $K=\ker\mathrm{Tr}_{\F_{q^d}/\F_q}$. As $\gcd(k,d)=1$, $\varphi^k-1$ has kernel $\F_q$ and image $K$; so the translation classes of $\alpha$ correspond to $\beta=\alpha^{q^k}-\alpha\in K\setminus\{0\}$, and the homotheties act freely on them, leaving $\chi^a(N\beta)$ unchanged. Thus the sum equals $\frac1{q-1}\sum_{0\ne\beta\in K}\chi^a(N\beta)$. Writing the indicator of $K$ as $\frac1q\sum_{t\in\F_q}\psi(t\,\mathrm{Tr}\,\beta)$, the term $t=0$ vanishes, and for $t\ne0$ Hasse--Davenport gives $\sum_{\beta}\chi^a(N\beta)\psi(\mathrm{Tr}(t\beta))=\bar\chi^a(t^d)(-1)^{d-1}g(\chi^a)^d=g(\chi^a)^d$. Hence $\sum_{0\ne\beta\in K}\chi^a(N\beta)=\frac{q-1}{q}g(\chi^a)^d$.
\end{proof}

\begin{corollary}\label{cor:cyc}
For $d=5$, $G(e_1,e_2)=J(e_1+e_2)$ holds whenever $e_1+e_2\ne0$ and $e_1e_2(e_1-e_2)=0$ ($12$ of the $20$ pairs; the case $e_1=e_2$ is Theorem~\ref{thm:d5}). For $d=7$ it holds for the $18$ vectors with one nonzero entry and the $6$ vectors $(a,a,a)$.
\end{corollary}

\noindent\textbf{Verified, not proved.} By exhaustive computation:
\begin{itemize}
\item $d=5$, $q=11,31,41$: $G(e_1,e_2)=J(e_1+e_2)$ for all $20$ pairs with $e_1+e_2\ne0$. Since $G(m,0)=J(m)$ is proved, this is equivalent to $\sum_\alpha\chi^m(C_1)\chi^y(C_2/C_1)$ being independent of $y$; the open cases are $y/m\in\{2,4\}$.
\item $d=7$, $q=29,43$: among the $294$ vectors $e$ with $\sum e_k\ne0$, $G(e)=J(\sum e_k)$ holds for exactly $60$, the same for both $q$: the $24$ of Corollary~\ref{cor:cyc}, and, writing indices modulo $7$ up to sign so that $k\mapsto2k$ permutes $\{C_1,C_2,C_3\}$, the $36$ vectors supported on $\{C_k,C_{2k}\}$ with exponents $(a,a)$ or $(a,-2a)$. For the other $234$, $|G(e)/J(\sum e_k)|$ lies in $[0.27,6.28]$ ($q=29$) and $[0.16,7.57]$ ($q=43$).
\end{itemize}
The laws $(a,a)$ and $(a,-2a)$ on $\{C_k,C_{2k}\}$ for $d=7$ are not invariant under the symmetric group of the roots, so they are not covered by the argument of Theorem~\ref{thm:red}.

\section*{Verification}
The ancillary script \texttt{VERIF\_THAKUR\_B\_D5.py} (pure Python, no arguments) checks Theorem~\ref{thm:all} for $n=d=3$ ($q=7,13,19,31$) and $n=d=5$ ($q=11,31,41$). In degree $5$ it also checks Theorem~\ref{thm:d5} (for $q=11$ with $S(P)$ computed directly as $\prod D_i\bmod P$), the decomposition $H=\mathrm{sgn}\oplus V_{(3,2)}$ through \eqref{eq:lef}, and the vanishing of the hook $\wedge^1$; it also checks, by pure combinatorics, the restriction argument of Theorem~\ref{thm:red}(3) for $d=5,7$. The closed form of Theorem~\ref{thm:all} was further compared with direct sums for $n=3,\dots,7$ and $q\in\{7,11,13,31\}$, and the degree-$7$ data come from the C program \texttt{d7types.c}. The two-point identities of Proposition~\ref{prop:twopoint} and the closed forms of the last section were checked by direct summation ($q=29$; $q=41,61$), and the order-$20$ data for $q=41,\dots,241$ come from a separate computation. The script also checks the $20$ pairs of the last section for $d=5$, $q=11$, with its own field arithmetic; the degree-$7$ statements of that section come from the C program \texttt{circ.c}, which computes $C_k$ as a determinant in a Kummer basis. A third C program, \texttt{kum7.c}, enumerating $\theta\in\F_{q^7}$ in a Kummer basis and computing $S(P)$ directly, confirms Theorem~\ref{thm:d5} for $d=7$ and $q=29,43$. The three C programs are stored verbatim in the ancillary file \texttt{c\_sources.py}, which writes them out; the ancillary file \texttt{indpgl.py} checks the character identity of Theorem~\ref{thm:pgl} for $d=5,7,11,13$.

\section*{Provenance}
The question is (B) of \cite{Th}. Lemma~\ref{lem:sqfree} is the relation between polynomial Gauss sums and discriminants recorded as (2.5) in \cite{Ma}; a proof is included for completeness. The work was carried out by Claude (Anthropic) under the direction of the author. Nothing in this note has been checked by a third party. Novelty has not been verified beyond a literature search; the cohomological framework is close to that of Denef and Loeser \cite{DL}, who study Selberg--Evans sums through the actions of the symmetric group and of Frobenius on the cohomology of hyperplane complements; Theorem~\ref{thm:all} is of the type of the classical evaluations of sums of polynomial Gauss sums and may be known in another form.

\end{document}